\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{graphicx,url,hyperref}
\usepackage[intlimits]{amsmath}
\usepackage{amssymb,amsthm,booktabs}
\hypersetup{hidelinks}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\begin{document}
\title{Real-field magnetization accuracy and nonuniform recovery of imaginary-field turning points in Curie--Weiss Landau truncations}
\author{Rongzhen Dai\\\small Independent Researcher, Yangzhou, Jiangsu 225000, China\\\small ORCID: 0009-0005-7165-0080\\\small \texttt{dairongzhen3@gmail.com}}
\date{}
\maketitle
\begin{abstract}
We compare the Landau truncation orders needed to predict real-field magnetization and recover the first imaginary-axis turning point in the Curie--Weiss model. On any fixed bounded real-field interval, the relative magnetization error has a geometric bound uniform above any fixed temperature greater than the critical temperature. For any prescribed tolerance, sufficiently high truncations whose free-energy polynomial degree is twice an odd integer meet it over a nonempty temperature interval below twice the critical temperature where they lose the turning point. Throughout that interval, the exact turning point lies inside the Taylor convergence disk in complex magnetization. We classify curvature roots and derive their loss thresholds. At each fixed temperature above the critical temperature and below twice its value, sufficiently high orders restore the first turning point. We give a divergent asymptotic law for the minimum restoring odd half-degree and bound the recovered turning magnetization and field.
\end{abstract}
\noindent\textbf{Keywords:} Series expansions, Classical phase transitions, Exact results

\section{Physical question and prior results}\label{sec:intro}
An approximate equation of state can reproduce equilibrium magnetization accurately over a tested real-field interval while altering the turning points of its continuation to imaginary fields.
In the exact Curie--Weiss equation of state, the vanishing slope at the first imaginary-axis turning point produces a branch point in the magnetization $m(h)$ obtained by inverting that equation. The corresponding imaginary field locates the Lee--Yang edge (Sec.~\ref{sec:model}).
We use the Curie--Weiss model, whose equation of state and limiting Lee--Yang zero support are known, as a benchmark~\cite{Kabluchko2025}.
The comparison asks two separate questions: how accurately does a truncation predict real equilibrium magnetization, and at which temperatures and orders does it preserve the first imaginary-axis turning point?
Here \emph{first} means the turning point reached first from $m=0$ along the positive imaginary-magnetization axis.
We write $t=T/J$ for temperature scaled by the coupling $J$, with critical value $t=1$. The free-energy truncation has degree $2N$.

Quantitative instability and conditional stability of analytic continuation are established~\cite{Trefethen2020}.
In statistical physics, finite-series, Pad\'e, conformal and uniformizing reconstructions have been compared with known equations of state and their complex singularities~\cite{Basar2022}.
Mukherjee, Rennecke and Skokov compare a direct mean-field quark--meson solution with Taylor and resummed descriptions, including truncation before the stationary equation is solved~\cite{Mukherjee2022}.
Karsch, Schmidt and Singh analyze the edge structure and additional singularities of polynomial Schofield representations~\cite{Karsch2024}.

When the analytic domain or Riemann surface and suitable bounds are supplied, constructive uniformization gives quantitative optimal-reconstruction results~\cite{CostinDunne2022}.
The dependence on noisy expansion coefficients has also been quantified for Pad\'e and conformal approximants~\cite{CostinNoise2022}.

The mathematical setting has a particularly direct predecessor.
Vargas studies Taylor partial sums, or \emph{sections}, of
\begin{equation}
 f(z)=\frac{a_0+Bz}{1-Az},\qquad a_0,A,B>0,
 \label{eq:vargas}
\end{equation}
and gives explicit section formulae, root bounds and spurious-root accumulation results~\cite[Sec.~2.1.1]{Vargas2012}.
The Curie--Weiss curvature belongs exactly to this family; the variable mapping is given in Sec.~\ref{sec:roots}.
The existing section theory provides the root-theoretic setting for the calculation below.
Our question is the quantitative relation among temperature, Landau order, real equilibrium response and recovery of the first imaginary-axis turning point.

An earlier preprint treated degree parity and the sextic Curie--Weiss example~\cite{DaiPreprint}.
We compare two order requirements within the same Landau family: a sufficient order for a prescribed real-field magnetization accuracy, uniform over $t\ge t_0>1$, and the smallest odd $N$ that restores the first imaginary-axis turning point.
The latter diverges as $t\to2^-$.
Together these results give nonempty temperature intervals within $1<t<2$ in which the truncation predicts real magnetization accurately and has no imaginary-axis turning point. In these intervals, the exact turning point lies within the Taylor convergence disk of the equation of state in the complex magnetization variable $m$.
We measure the curvature residual as the derivative of the truncated dimensionless field $y=h/J$ with respect to $m$, evaluated at the exact imaginary-axis turning magnetization, where the exact derivative is zero.
Along $t=2-1/N$ with odd $N$, the relative error against the exact response at the same temperature tends to zero on every fixed bounded real-field interval, while the curvature residual at the exact turning magnetization tends to $e^{-1}$.
For example, at $t=17/9$ the degree-$18$ truncation has a uniform relative magnetization-error bound below $6.70\times10^{-5}\%$ on $0<|h/J|\le0.1$, and a curvature residual $(8/9)^9$ at the exact turning magnetization.
We also bound root locations and turning-field errors and compare the three-coefficient polynomial section with the $[1/1]$ rational reconstruction.
Sections~\ref{sec:model}--\ref{sec:field} present these results; Appendix~\ref{app:asymptotic} gives the threshold asymptotics.

\section{Equilibrium model and the physical edge reference}\label{sec:model}
Let $J>0$, $t=T/J>1$ and $y=h/J$.
For dimensionless magnetization $m$, the zero-field free energy divided by $J$, up to an additive constant, is
\begin{equation}
 F(m;t)=-\frac{m^2}{2}+\frac{t}{2}
 \big[(1+m)\log(1+m)+(1-m)\log(1-m)\big],
 \qquad -1<m<1.
 \label{eq:free}
\end{equation}
Its equilibrium equation is
\begin{equation}
 g(m;t)=t\artanh m-m=y.
 \label{eq:eos}
\end{equation}
The derivative $g'(m;t)=\partial_m^2F(m;t)$ is the free-energy curvature.
On the equilibrium branch it is the inverse of the dimensionless isothermal susceptibility
$\chi_y=\partial m/\partial y$, so that $g'=\chi_y^{-1}$.
The degree-$2N$ Landau truncation has equation of state
\begin{equation}
 g_N(m;t)=t\sum_{k=0}^{N-1}\frac{m^{2k+1}}{2k+1}-m=y.
 \label{eq:trunc}
\end{equation}
The derivatives of both maps are at least $t-1$ on their respective real domains.
The exact map diverges at $m=\pm1$, and the truncated free energy is globally strictly convex and stable.
Each finite real field therefore has a unique exact equilibrium magnetization $m(y;t)$ and a unique truncated equilibrium magnetization $m_N(y;t)$.
The truncated Landau equilibrium is taken over $m\in\mathbb R$.
Proposition~\ref{prop:response} shows that, on each fixed bounded real-field interval, it lies in the physical range $(-1,1)$ for all sufficiently large $N$.

Write $m=\ii\mu$ and $y=\ii\vartheta$.
The dimensionless imaginary-field maps are
\begin{align}
 \Theta(\mu;t)&=t\arctan\mu-\mu, \nonumber\\
 \Theta_N(\mu;t)&=t\sum_{k=0}^{N-1}
 \frac{(-1)^k\mu^{2k+1}}{2k+1}-\mu.
 \label{eq:theta}
\end{align}
With $x=\mu^2$ and $s=t-1$, their derivatives become
\begin{equation}
 P(x;t)=\frac{t}{1+x}-1,\qquad
 P_N(x;t)=t\sum_{k=0}^{N-1}(-x)^k-1.
 \label{eq:curvature}
\end{equation}
The exact first turning point is
\begin{equation}
 x_*=s,\qquad \mu_*=\sqrt{s},\qquad
 \vartheta_*=t\arctan\sqrt{s}-\sqrt{s}.
 \label{eq:exactedge}
\end{equation}
The logarithms in $F$ and the function $\artanh m$ have branch points at $m=\pm1$,
so the Landau expansion about $m=0$ has convergence disk $|m|<1$.
For $t>1$, the exact turning point $m_*=\ii\sqrt{t-1}$ lies inside this disk precisely when $1<t<2$.
It reaches the Taylor boundary at $t=2$, above the thermodynamic critical temperature $t=1$.

For $0<\beta<1$, Kabluchko gives the positive endpoint of the limiting Curie--Weiss Lee--Yang zero support as
\begin{equation}
 a_\beta=\arccos\sqrt{\beta}-\sqrt{\beta-\beta^2},
 \label{eq:zerobridge}
\end{equation}
with $\beta=J/T$ and magnetic source $h/T$~\cite[Corollary~2.7 and Remark~2.8]{Kabluchko2025}.
Substituting $\beta=1/t$ gives $a_\beta=\vartheta_*/t$:
$\arctan\sqrt{t-1}=\arccos\sqrt{1/t}$ and
$\sqrt{t-1}/t=\sqrt{\beta-\beta^2}$.
Equation~\eqref{eq:exactedge} therefore gives the Lee--Yang edge of the exact Curie--Weiss model in the present normalization.

Since $g_N'(0;t)=t-1>0$, the inverse equation of state has a unique analytic branch through $m=y=0$.
Along the positive imaginary-magnetization axis it is followed using $m=\ii\mu$ and $y=\ii\Theta_N(\mu;t)$ up to the first curvature zero, when present.
A simple positive root of $P_N$ gives an ordinary turning point on this branch; its critical field is compared with the exact model's Lee--Yang edge.
A double root gives a stationary point without a derivative sign change and is classified separately;
negative-$\mu$ counterparts follow by symmetry.

\paragraph{Computational methods}
The exact algebra and numerical procedures are specified in the propositions
and in the accompanying verification scripts.
Figures~\ref{fig:boundary} and \ref{fig:direct} are produced from the stated
analytic expressions and saved numerical results by reproducible
Python/matplotlib scripts. AI assistance supported the development of the scripts and symbolic and numerical checks. The scripts evaluate the threshold equation, real-field error bounds and turning fields from the formulas below.

\section{Exact root counts, loss thresholds and location bounds}\label{sec:roots}
\begin{proposition}[All-order classification]\label{prop:counts}
For even $N\ge2$, $P_N$ has exactly one positive root $x_N$, which is simple and satisfies $0<x_N<s$.
For odd $N\ge3$, let $t_N>1$ solve
\begin{equation}
 t_N(t_N-1)^{N-1}=\frac{(N-1)^{N-1}}{N^N}.
 \label{eq:threshold}
\end{equation}
Then $1<t<t_N$ gives exactly two simple positive roots with
$s<x_-<x_+<1$; $t=t_N$ gives one double positive root; and $t>t_N$ gives no positive root.
For $N=1$, $P_1=t-1>0$.
\end{proposition}

\begin{proof}
Multiplication by $1+x$ preserves signs on $x\ge0$ and gives
\begin{equation}
 Q_N(x;t)=(1+x)P_N(x;t)=s-x-t(-x)^N.
 \label{eq:q}
\end{equation}
For even $N$, this is $s-x-tx^N$, strictly decreasing from a positive value at zero to a negative value at $x=s$.
For odd $N$, $Q_N=s-x+tx^N$ is strictly convex on $x>0$.
Its unique minimum is attained at
\begin{equation}
 z=(Nt)^{-1/(N-1)},\qquad
 Q_N(z;t)=s-\frac{N-1}{N}z.
 \label{eq:qmin}
\end{equation}
The zero-minimum condition is Eq.~\eqref{eq:threshold}, whose left side is strictly increasing for $t>1$.
At equality, $Q_N''(z)>0$, so the root is exactly double.
When the minimum is negative, $s<z<1$, while $Q_N(s)>0$ and $Q_N(1)=2s>0$.
Strict convexity therefore puts the two roots between $s$ and $1$.
\end{proof}

At the exact turning magnetization, Eq.~\eqref{eq:q} gives the curvature residual
\begin{equation}
 P_N(s;t)-P(s;t)=P_N(s;t)=(-1)^{N+1}s^N,\qquad s=t-1.
 \label{eq:curvatureresidual}
\end{equation}
Proposition~\ref{prop:counts} determines whether any positive root exists; Eq.~\eqref{eq:curvatureresidual} measures the curvature mismatch at the exact turning magnetization.

The smaller odd-$N$ root is the first turning point reached from $\mu=0$.
The second root is an additional turning point of the truncated map.
Writing the first turning point as $\mu_N=\sqrt{x_N}$, we have $\mu_N<\mu_*$ for even $N$ and $\mu_N>\mu_*$ for odd $N$ whenever the latter turning point exists.

For the existing section representation, Eq.~\eqref{eq:curvature} corresponds to $a_0=s$, $A=B=1$ in Eq.~\eqref{eq:vargas}, with $P_N(x)=s_{N-1}(f;-x)$.
The section root bound already places its roots inside the unit circle~\cite[Sec.~2.1.1]{Vargas2012}.
Proposition~\ref{prop:counts} resolves the temperature-dependent positive-$x$ roots within this setting.

\begin{proposition}[Thresholds and a location bound]\label{prop:location}
Along odd $N$,
\begin{equation}
 \frac43=t_3<t_5<t_7<\cdots<2,\qquad t_N\longrightarrow2.
 \label{eq:tlimit}
\end{equation}
Fix $1<t<2$ and choose
$0<\eta<\min(s,1-s)$.
If
\begin{equation}
 t(s+\eta)^N<\eta,
 \label{eq:certificate}
\end{equation}
the first positive root of either parity lies in $(s-\eta,s+\eta)$ and is simple.
For odd $N$ the second positive root is in $(s+\eta,1)$.
\end{proposition}

\begin{proof}
For odd $N$, set $S_N=(1+x^N)/(1+x)$, so $P_N=tS_N-1$.
Its derivative has numerator
$Nx^{N-1}+(N-1)x^N-1$, strictly increasing for $x>0$, with its zero in $(0,1)$.
On this interval $S_{N+2}<S_N$.
Also $S_N>1/2$ for every $x\ge0$: for $x<1$ this follows from $S_N>1/(1+x)$, and for $x\ge1$ from $S_N\ge1$.
Thus $t_{N+2}>t_N$ and $t_N<2$.
Taking logarithms in Eq.~\eqref{eq:threshold} gives $\log(t_N-1)\to0$.

For the location bound, put $a=s-\eta$, $b=s+\eta$.
For even $N$, $Q_N(a)=\eta-ta^N>0$ and $Q_N(b)=-\eta-tb^N<0$.
For odd $N$, $Q_N(a)=\eta+ta^N>0$ and $Q_N(b)=-\eta+tb^N<0$, followed by $Q_N(1)>0$.
Proposition~\ref{prop:counts} supplies uniqueness or the two-root classification.
The strict signs exclude the double-root case.
\end{proof}

Table~\ref{tab:thresholds} evaluates the exact threshold equation.
A sufficient order for the location condition is
\begin{equation}
 N>\frac{\log(t/\eta)}{-\log(s+\eta)}.
 \label{eq:locationorder}
\end{equation}
At each fixed $1<t<2$, the first roots of both parity subsequences converge to $s$.
The additional odd-$N$ root tends to $1$: for each fixed $s<b<1$, $Q_N(b)\to s-b<0$ and $Q_N(1)>0$.

\begin{table}[t]
\centering
\caption{Loss thresholds for odd $N$, evaluated from Eq.~\eqref{eq:threshold} and rounded to six significant digits.
$N$ is half the free-energy degree.}\label{tab:thresholds}
\begin{tabular}{rrr}
\toprule
Degree $2N$ & $N$ & $t_N$\\
\midrule
6 & 3 & 1.33333\\
10 & 5 & 1.48466\\
14 & 7 & 1.57457\\
18 & 9 & 1.63514\\
42 & 21 & 1.79434\\
202 & 101 & 1.93920\\
\bottomrule
\end{tabular}
\end{table}

\section{Nonuniform restoration as the Taylor boundary is approached}\label{sec:order}
Let $t=2-\delta$, with $0<\delta<1$.
Define $N_{\min}(\delta)$ as the smallest odd $N\ge3$ for which $t<t_N$, so that the map has two simple positive roots.
At $t=t_N$, these roots coalesce into a double root.
The required free-energy degree is $2N_{\min}$.

Put $\delta_N=2-t_N$ and $L_N=\log(2N)+1$.
The exact threshold equation gives
\begin{equation}
 \delta_N=\frac{L_N}{N}
 -\frac{L_N^2-L_N+1}{2N^2}
 +O\!\left(\frac{L_N^3}{N^3}\right).
 \label{eq:thresholdasympt}
\end{equation}
As $\delta\to0^+$, inversion along odd integers yields
\begin{equation}
 \begin{split}
 N_{\min}(\delta)\delta={}&\log(1/\delta)+\log\log(1/\delta)
 +1+\log2\\
 &+O\!\left(\frac{\log\log(1/\delta)}{\log(1/\delta)}\right).
 \end{split}
 \label{eq:minorder}
\end{equation}
Appendix~\ref{app:asymptotic} supplies the expansion and inversion.
The exact inequality used for finite-order decisions is
\begin{equation}
 \log t+(N-1)\log(t-1)+\log N
 -(N-1)\log(1-1/N)<0.
 \label{eq:logtest}
\end{equation}
It is equivalent to $t<t_N$.
Table~\ref{tab:minorder} evaluates it and checks the preceding odd integer.
Equation~\eqref{eq:minorder} describes the asymptotic growth; the finite-order test remains Eq.~\eqref{eq:logtest}.

\begin{table}[t]
\centering
\caption{Minimum restoring odd half-degree from Eq.~\eqref{eq:logtest}.}\label{tab:minorder}
\begin{tabular}{rrr}
\toprule
$\delta=2-t$ & $N_{\min}$ & Degree $2N_{\min}$\\
\midrule
$10^{-1}$ & 55 & 110\\
$10^{-2}$ & 839 & 1678\\
$10^{-3}$ & 10995 & 21990\\
$10^{-6}$ & 18422207 & 36844414\\
\bottomrule
\end{tabular}
\end{table}

\section{Real-field magnetization accuracy and a persistent loss sequence}\label{sec:response}
\begin{proposition}[Real-field response bound uniform in temperature]\label{prop:response}
Fix $t_0>1$, a finite $H>0$ and $0<\rho<1$ such that $g(\rho;t_0)\ge H$.
For every $N\ge1$, the unique equilibrium solutions satisfy
\begin{equation}
 \sup_{t\ge t_0}\sup_{0<|y|\le H}
 \frac{|m_N(y;t)-m(y;t)|}{|m(y;t)|}
 \le E_N:=
 \frac{t_0}{(t_0-1)(1-\rho^2)}\frac{\rho^{2N}}{2N+1}.
 \label{eq:responsebound}
\end{equation}
The relative error at zero is defined by its continuous limit.
An explicit admissible choice is $\rho=\tanh((H+1)/t_0)$.
If $E_N<(1-\rho)/\rho$, both responses lie in $(-1,1)$ throughout this temperature and field range.
\end{proposition}
\begin{proof}
For $0<m<1$, the positive remainder obeys
\begin{equation}
 r_N(m;t)=g(m;t)-g_N(m;t)
 \le\frac{tm^{2N+1}}{(2N+1)(1-m^2)}.
 \label{eq:realremainder}
\end{equation}
For $t\ge t_0$ and $0<y\le H$, monotonicity gives $0<m\le\rho$ and $m_N>m$.
At these two solutions,
\begin{equation}
 g_N(m_N;t)-g_N(m;t)=g(m;t)-g_N(m;t)=r_N(m;t).
 \label{eq:inversecomparison}
\end{equation}
Since $g_N'\ge t-1$ on the whole real axis, the mean value theorem gives
$m_N-m\le r_N(m;t)/(t-1)$.
Divide by $m$, use the monotonicity of $m^{2N}/(1-m^2)$ and $t/(t-1)\le t_0/(t_0-1)$ to obtain Eq.~\eqref{eq:responsebound}.
For the explicit choice of $\rho$, $g(\rho;t_0)=H+1-\rho>H$.
The bound $|m_N|\le\rho(1+E_N)<1$ gives the physical-range assertion.
Negative fields follow by odd symmetry; the equal inverse slopes at zero give the continuous limit.
\end{proof}

\begin{corollary}[Real-response tolerance with a missing turning point]\label{cor:interval}
Fix $1<t_0<2$, a finite $H>0$ and $\varepsilon>0$.
Choose $\rho$ as in Proposition~\ref{prop:response} and any odd $N\ge3$ large enough that
$E_N\le\varepsilon$ and $E_N<(1-\rho)/\rho$.
Throughout the nonempty temperature interval
\begin{equation}
 \max\{t_0,t_N\}<t<2,
 \label{eq:toleranceinterval}
\end{equation}
the real-field relative magnetization error is at most $\varepsilon$ on $0<|y|\le H$, both real responses are in $(-1,1)$, and the truncated map has no imaginary-axis turning point, while the exact turning point satisfies $|m_*|=\sqrt{t-1}<1$.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:responsebound} gives the response and physical-range statements.
Propositions~\ref{prop:counts} and \ref{prop:location} give $t_N<2$ and the absence of positive curvature roots for $t>t_N$.
\end{proof}

Thus a sufficient order for a given real-response tolerance on a fixed finite field interval can be chosen uniformly in $t\ge t_0$.
By contrast, the minimum restoring odd half-degree diverges as $t\to2^-$ according to Eq.~\eqref{eq:minorder}.
The following sequence gives an explicit realization of this separation.

\begin{corollary}[Every fixed bounded real-field interval]\label{cor:sequence}
For odd $N\ge3$, choose
\begin{equation}
 \tau_N=2-\frac1N.
 \label{eq:sequence}
\end{equation}
At $t=\tau_N$, the truncated map has no imaginary-axis turning point, while the exact one lies at
$\mu_*^2=1-1/N<1$.
For each fixed finite $H>0$, choose $0<\rho_H<1$ with
$g(\rho_H;5/3)\ge H$.
Then
\begin{equation}
 \sup_{0<|y|\le H}
 \frac{|m_N(y;\tau_N)-m(y;\tau_N)|}{|m(y;\tau_N)|}
 \le \frac{5}{2(1-\rho_H^2)}
       \frac{\rho_H^{2N}}{2N+1}
 \longrightarrow0.
 \label{eq:finitewindowbound}
\end{equation}
An explicit admissible choice is
\begin{equation}
 \rho_H=\tanh\!\left(\frac{3(H+1)}5\right).
 \label{eq:rhoH}
\end{equation}
The convergence is geometric in $N$ on each such interval, with constants depending on $H$.
For all sufficiently large odd $N$, both equilibrium responses lie in $(-1,1)$ throughout $|y|\le H$.
\end{corollary}
\begin{proof}
At $t=\tau_N$, the minimum in Eq.~\eqref{eq:qmin} is
\begin{equation}
 \min Q_N=\frac{N-1}{N}
 \left[1-(2N-1)^{-1/(N-1)}\right]>0.
 \label{eq:sequencemin}
\end{equation}
Thus $P_N$ has no positive root.
Since $\tau_N\ge5/3$,
$g(\rho_H;\tau_N)\ge g(\rho_H;5/3)\ge H$.
Apply Proposition~\ref{prop:response} with $t_0=5/3$ to obtain Eq.~\eqref{eq:finitewindowbound}.
For the explicit choice in Eq.~\eqref{eq:rhoH},
$g(\rho_H;5/3)=H+1-\rho_H>H$.

Let $E_{N,H}$ denote the right side of Eq.~\eqref{eq:finitewindowbound}.
The bound $|m_N|\le\rho_H(1+E_{N,H})$ places $m_N$ in $(-1,1)$ as soon as
$E_{N,H}<(1-\rho_H)/\rho_H$.
This holds for all sufficiently large $N$ because $0<\rho_H<1$.
\end{proof}

Along this odd-$N$ sequence, Eq.~\eqref{eq:curvatureresidual} becomes
\begin{equation}
 P_N(1-1/N;\tau_N)=\left(1-\frac1N\right)^N\longrightarrow e^{-1},
 \qquad P(1-1/N;\tau_N)=0.
 \label{eq:residuallimit}
\end{equation}
Thus the real-field response error tends to zero while the curvature mismatch at the moving exact turning magnetization tends to a nonzero constant.

On the fixed interval $0<|h/J|\le0.1$, taking $\rho=1/2$ gives the simple specialization
\begin{equation}
 \sup_{0<|y|\le0.1}
 \frac{|m_N(y;\tau_N)-m(y;\tau_N)|}{|m(y;\tau_N)|}
 \le\frac{10}{3}\frac{4^{-N}}{2N+1}.
 \label{eq:sequencebound}
\end{equation}
Here $g(1/2;5/3)>0.1$.
The polynomial inequality
\[
 g_N(1/2;\tau_N)\ge(\tau_N-1)/2\ge1/3>0.1
\]
also ensures $m_N<1/2$ for every odd $N\ge3$ on this window.
Table~\ref{tab:response} gives these analytic upper bounds.
Each member of the sequence has its exact turning point strictly inside $|m|<1$.
The temperature varies with $N$ and the distance to the Taylor-circle boundary shrinks:
$1-\mu_*\sim1/(2N)$.
At fixed $1<t<2$, Proposition~\ref{prop:location} gives the complementary restoration result.
Figure~\ref{fig:boundary} displays these two behaviors.
Figure~\ref{fig:direct} shows the degree-$18$ example directly through its pointwise real-field error and its imaginary-axis curvature.

\begin{table}[t]
\centering
\caption{Analytic bounds from Eq.~\eqref{eq:sequencebound}, expressed as percentages and rounded upwards to five significant digits.
The interval $0<|h/J|\le0.1$ is the same for every row; coordinates are rounded to six significant digits.}\label{tab:response}
\begin{tabular}{rrrr}
\toprule
$N$ & $\tau_N$ & Exact $\mu_*$ & Error bound (\%)\\
\midrule
3 & $5/3$ & 0.816497 & $0.74405$\\
5 & $9/5$ & 0.894427 & $0.029593$\\
7 & $13/7$ & 0.925820 & $0.0013564$\\
9 & $17/9$ & 0.942809 & $6.6925\times10^{-5}$\\
21 & $41/21$ & 0.975900 & $1.7626\times10^{-12}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{Figure_1.pdf}
\caption{Direct polynomial truncations along odd $N$.
(a) Exact loss thresholds $t_N$ from Eq.~\eqref{eq:threshold} and the sequence $\tau_N=2-1/N$.
For $1<t<t_N$ there are two simple positive curvature roots; above $t_N$ there are none.
(b) Analytic real-field relative magnetization-error bounds along $\tau_N$, on the fixed interval $0<|h/J|\le0.1$.
Along this varying-temperature sequence, the error bound decreases while every truncated map remains free of imaginary-axis turning points.
The exact turning point lies at $|m_*|=\sqrt{1-1/N}<1$ and approaches the Taylor boundary as $N$ grows.}\label{fig:boundary}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{Figure_2.pdf}
\caption{Direct comparison at $t=17/9$, $N=9$ (free-energy degree $18$).
(a) Pointwise relative magnetization error computed from the exact and truncated real-field equations at the same temperature.
The error is even in $y$, so positive fields are shown; its continuous zero-field limit is zero.
These computed values are distinct from the uniform analytic upper bounds in Table~\ref{tab:response}.
(b) Imaginary-axis curvature, $\Theta'(\mu)=P(\mu^2)$ and $\Theta_N'(\mu)=P_N(\mu^2)$.
The exact curve crosses zero at $\mu_*=\sqrt{8/9}$, while the truncated curve stays positive; at this same magnetization its curvature is $(8/9)^9\approx0.346439$.
All plotted values and the generating script are supplied in the computational supplement.}\label{fig:direct}
\end{figure}

\section{Turning-field errors and the rational baseline}\label{sec:field}
A curvature-root interval controls the associated imaginary-field coordinate.
Let $a=s-\eta$, $b=s+\eta<1$ enclose the first positive root $x_N$, and put
\begin{equation}
 d_\eta=\max\{\sqrt{s}-\sqrt{a},\sqrt{b}-\sqrt{s}\}.
 \label{eq:deta}
\end{equation}
Then
\begin{equation}
 \left|\Theta_N(\sqrt{x_N})-\Theta(\sqrt{s})\right|
 \le
 \frac{tb^{N+1/2}}{2N+1}+t\sqrt{b}\,d_\eta^2.
 \label{eq:fieldbound}
\end{equation}
For a positive argument, finite geometric summation followed by integration gives the exact identity
\begin{equation}
 \Theta(\mu)-\Theta_N(\mu)
 =t(-1)^N\int_0^\mu\frac{u^{2N}}{1+u^2}\,\mathrm du.
 \label{eq:imagremainder}
\end{equation}
Its magnitude is at most $t\mu^{2N+1}/(2N+1)$.
Also $\Theta'(\sqrt{s})=0$ and
$|\Theta''(u)|\le2t\sqrt b$ on $[0,\sqrt b]$.
Taylor's theorem at the exact turning point gives the quadratic displacement term in Eq.~\eqref{eq:fieldbound}.
The location premise can be established by Eq.~\eqref{eq:certificate} or direct endpoint signs.

Table~\ref{tab:fields} reports first turning-field coordinates of truncated saddle maps.
The reference is the complete model's physical edge, Eq.~\eqref{eq:exactedge}.
Signed relative errors are computed before rounding.
At $t=1.9$, degree $8$ underestimates the field by approximately $6.08\%$, degree $40$ by $0.252\%$, and degree $18$ has no imaginary-axis turning point.
Even-$N$ first turning fields underestimate the reference.
A restored odd-$N$ first turning field overestimates it: its first extremum lies beyond $\mu_*$ and Eq.~\eqref{eq:imagremainder} already puts $\Theta_N(\mu_*)$ above $\vartheta_*$.

\begin{table}[t]
\centering
\caption{First truncated saddle-map turning fields and signed relative errors,
$100(\vartheta_N-\vartheta_*)/\vartheta_*$, rounded to six significant digits.
A dash means no positive curvature root.
The exact fields at $t=1.1,1.5,1.9$ are respectively
$0.0206773$, $0.216113$ and $0.493550$.}\label{tab:fields}
\small
\begin{tabular}{rrrr}
\toprule
$t$ & $N$ & $\vartheta_N$ & Error (\%)\\
\midrule
1.1 & 3 & 0.0207244 & $+0.227384$\\
1.1 & 4 & 0.0206738 & $-0.0172399$\\
1.1 & 9 & 0.0206773 & $+8.12000\times10^{-8}$\\
1.5 & 3 & --- & ---\\
1.5 & 4 & 0.212151 & $-1.83310$\\
1.5 & 9 & 0.216190 & $+0.0357568$\\
1.9 & 4 & 0.463556 & $-6.07727$\\
1.9 & 9 & --- & ---\\
1.9 & 20 & 0.492307 & $-0.251935$\\
\bottomrule
\end{tabular}
\end{table}

The first three exact curvature coefficients are $s,-t,t$.
Their $[1/1]$ Pad\'e approximant is
\begin{equation}
 R(x)=\frac{s-x}{1+x}=\frac{t}{1+x}-1=P(x).
 \label{eq:pade}
\end{equation}
It therefore recovers the exact turning point at every $t>1$.
Integration with $\Theta(0)=0$ recovers the complete imaginary-field map as well.
The polynomial section $P_3(x)=s-tx+tx^2$ and the $[1/1]$ Pad\'e approximant use the same three curvature coefficients;
higher-order sections $P_N$ with $N>3$ use additional coefficients.
At the three-coefficient level, the rational form reconstructs $P(x)$ exactly,
whereas $P_3$ loses its positive roots for $t>4/3$.

\section{Interpretation and conclusion}\label{sec:conclusion}
For the Curie--Weiss Landau family, a prescribed relative accuracy of real equilibrium magnetization on any fixed finite field interval has a sufficient truncation order uniform over $t\ge t_0>1$.
For sufficiently large odd $N$, this accuracy holds throughout a nonempty temperature interval below $t=2$ in which the truncated map lacks an imaginary-axis turning point and the exact turning point remains inside the magnetization Taylor disk.
Along $t=2-1/N$ with odd $N$, the real-response error tends to zero while the curvature residual at the exact turning magnetization tends to $e^{-1}$.

At each fixed $1<t<2$, sufficiently high orders restore the first turning point, but the minimum restoring odd half-degree diverges as $t\to2^-$.
The exact root classification, temperature thresholds, restoring-order asymptotic and finite-order field bounds quantify this difference between the two accuracy requirements.
The three-coefficient comparison of $P_3$ with the exact $[1/1]$ rational reconstruction additionally separates representation choice at equal input.
Together the response and root estimates provide explicit temperature--order checks for using a Landau equation of state to predict real magnetization and infer imaginary-field turning geometry.

\appendix
\section{Threshold expansion and the restoring odd order}\label{app:asymptotic}
Taking logarithms of Eq.~\eqref{eq:threshold} gives
\begin{equation}
 \log t_N+(N-1)\log(t_N-1)
 =(N-1)\log(N-1)-N\log N.
 \label{eq:asymptlog}
\end{equation}
The right side is
$-\log N-1+(2N)^{-1}+O(N^{-2})$.
First Eq.~\eqref{eq:asymptlog} gives $\delta_N=O(\log N/N)$.
Insert $\log(2-\delta_N)$ and $\log(1-\delta_N)$ with their Taylor remainders.
Matching successive orders yields Eq.~\eqref{eq:thresholdasympt}.
In particular,
\begin{equation}
 N\delta_N=\log(2N)+1+O(\log^2N/N).
 \label{eq:leadingdelta}
\end{equation}
For $N=N_{\min}(\delta)$, strict restoration and minimality give
$\delta_N<\delta\le\delta_{N-2}$.
Applying Eq.~\eqref{eq:leadingdelta} at the two adjacent odd integers gives
\begin{equation}
 N\delta=\log N+1+\log2+O(\log^2N/N).
 \label{eq:inversionsqueeze}
\end{equation}
Write $L=\log(1/\delta)$ and $X=N\delta$.
Equation~\eqref{eq:inversionsqueeze} implies $X/L\to1$ and then
\begin{equation}
 X=L+\log X+1+\log2+O(\delta L).
 \label{eq:invert}
\end{equation}
Thus $X=L+O(\log L)$ and $\log X=\log L+O(\log L/L)$.
This proves Eq.~\eqref{eq:minorder}.
Changing the odd-integer choice at an exact threshold changes $N\delta$ by at most $2\delta$ and preserves the asymptotic constant.

\section*{AI disclosure}
Anthropic Claude and OpenAI Codex assisted with mathematical exploration,
literature searches, manuscript drafting and language editing, code development,
and symbolic and numerical checks. The derivations in the text and the
reproducible checks in the computational supplement document the validation of
the curvature identities, root calculations and numerical comparisons.
The author takes responsibility for the manuscript and its scientific interpretation.

\section*{Data and code availability}
The accompanying \texttt{Computational\_supplement.zip} provides the verification and figure-generation scripts, machine-readable results, and instructions for reproducing the exact-algebra and high-precision calculations.
The archived preprint in Ref.~\cite{DaiPreprint} contains the earlier analysis.

\section*{Author contributions}
Rongzhen Dai: Conceptualization, Methodology, Formal analysis, Software,
Validation, Visualization, Writing--original draft, Writing--review and editing.

\section*{Funding}
This research received no specific grant from funding agencies in the public, commercial or not-for-profit sectors.

\section*{Declaration of competing interest}
The author declares no competing financial or non-financial interests.

\clearpage
\noindent\textit{Public preprint and associated materials:} \url{https://doi.org/10.5281/zenodo.25447225}. The text and supplementary analyses above are compiled from the corresponding source files.
\end{document}